\documentclass[a4paper,11pt]{article}
\usepackage[margin=25mm,top=23mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}
\definecolor{ink}{HTML}{155664}
\definecolor{lightink}{HTML}{56717B}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={The one-sided two-sample DKW inequality for unequal sample sizes},pdfauthor={Wentao Meng (contributor)}}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.8em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{1.5ex plus 0.4ex}{.8ex}
\titlespacing*{\subsection}{0pt}{1.3ex plus 0.4ex}{.6ex}
\setlist{itemsep=0pt,topsep=.3em,leftmargin=1.6em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\atanh}{\operatorname{atanh}}
\begin{document}
\noindent{\small\color{lightink} PROBABILITY \quad / \quad PREPRINT \hfill 15 December 2026}\par
\vspace{.55em}
{\noindent\LARGE\bfseries The one-sided two-sample DKW inequality\\[.11em]for unequal sample sizes\par}
\smallskip
\noindent{\color{ink}A classification, a finite-population correction, and a standard-library verifier}\par
\noindent{\large Wentao Meng}\quad{\small Contributor \quad\href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}}\par
\noindent{\color{ink}\rule{\linewidth}{.65pt}}\par
\noindent\textbf{Abstract.}
We give a computer-assisted argument for the one-sided two-sample Dvoretzky--Kiefer--Wolfowitz inequality with prefactor one. For unequal sample sizes we find exactly five exceptional pairs. The proof uses a real displacement of a binomial likelihood, followed by a lower bound on the distance by which a random path first crosses a barrier. The latter estimate is needed when the sample sizes are close. A separate finite calculation covers all smaller sample sizes, including unbounded ratios. We derive the inequalities proposed by Greene and Wellner, with a stronger exponent that is optimal at every even population size for the one-sided bound uniform over sampling fractions.

\smallskip
\noindent{\small\color{lightink}\textbf{Provenance.} This contribution was produced primarily with OpenAI Codex, which developed the argument, wrote the verification code and drafted the text. The contributor directed the work and has checked and understood parts of it. The proofs have not been externally refereed or formally verified.}\par

\section{Statements and conventions}
Let $F_m,G_n$ be the empirical distribution functions of two independent samples from the same continuous distribution. Put $N=m+n$, $\omega=mn/N$ and
\[
 D^+=\sup_t(F_m(t)-G_n(t)),\qquad
 D^-=\sup_t(G_n(t)-F_m(t)),\qquad D=\max(D^+,D^-).
\]
\begin{theorem}\label{main}
Let $1\le m<n$. The inequality
\begin{equation}\label{target}
 \Pp(D^+\ge d)\le \exp(-2\omega d^2)
\end{equation}
holds for every $d\ge0$ except for the five sample-size pairs below. For each such pair the table gives the unique failing mesh point $d_*$ on the grid $h/(mn)$, $h\in\mathbb Z_{>0}$. The entire interval of failure is
$\sqrt{-\log P/(2\omega)}<d\le d_*$, where $P=\Pp(D^+\ge d_*)$. The conclusion is unchanged for $D^-$.
\end{theorem}
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
$(m,n)$&$(1,2)$&$(1,3)$&$(2,3)$&$(2,4)$&$(3,6)$\\
\midrule
$d_*$&1&1&1&$1/2$&$1/3$\\
$P$&$1/3$&$1/4$&$1/10$&$8/15$&$9/14$\\
$2\omega d_*^2$&$4/3$&$3/2$&$12/5$&$2/3$&$4/9$\\
\bottomrule
\end{tabular}
\end{center}
\begin{corollary}\label{finite}
For unequal sizes the corresponding two-sided bound $2\exp(-2\omega d^2)$ holds for all $d\ge0$ except for $(1,2),(1,3),(2,3)$, up to interchange of the samples. For all positive $m,n$, including equal sizes, put $c_N=(N/2)\log(1+2/N)$. Then
\[
 \Pp(D^+\ge d)\le\ee^{-2c_N\omega d^2},
 \qquad \Pp(D\ge d)\le2\ee^{-2c_N\omega d^2}.
\]
For even $N$ the common one-sided coefficient $c_N$ is best possible.
\end{corollary}

The unequal-size two-sided classification is the subject of the earlier preprint of Meng \cite{meng}. The one-sided question appears at the end of that paper. The two failures reported in its numerical discussion concern the range $1\le m<n$, $4\le n\le100$ in its table. Our theorem also includes $n=2,3$. Our small-size argument uses the rank likelihoods from that project. We do not assume its two-sided theorem or its numerical results. The distinction between the tails matters because a two-sided argument can exploit the intersection of the two crossing events. The present proof works with one crossing event throughout. Related exact lattice recursions appear in \cite{cui}. For equal sizes see Wei and Dudley \cite{wd}.

\subsection{A backward path}
Only $0<d\le1$ requires work. Write
\[
 k=n/m,\quad z=1/k,\quad p=m/N,\quad q=n/N,\quad
 \beta=q-p,\quad x=md,\quad T=2\omega d^2=2q x^2/m .
\]
In pooled rank order the labels form a uniform word with $m$ red and $n$ blue letters. Erase letters from the right, and denote the remaining counts by $X,Y$. Since every prefix occurs, the required probability $P_*$ is that of ever reaching
\begin{equation}\label{barrier}
 X-zY\ge x .
\end{equation}
Reversing the word interchanges $D^+$ and $D^-$. We refer to the first such time as the hit.

\section{Small barriers and a displaced binomial likelihood}
The process $X/[p(X+Y)]$ is a martingale until only one letter remains. At a hit its value is at least $X/(X-qx)\ge 1/(1-qd)$. Thus $P_*\le1-qd\le\ee^{-T}$ whenever $x\le1/2$.

Suppose $x\le z$. Until $X=0$ or $Y=0$, $kX/(Y+1)$ is also a martingale, by direct conditional averaging. A hit cannot follow $X=0$, and at $Y=0$ with $X>0$ a hit has already occurred. At a hit the second process is at least $X/(X-x+z)$. Give it weight $b=x/[z(1+z-x)]$ and the first process weight $1-b$. As $(1-b)(-qx)+b(z-x)=0$, convexity of $v\mapsto X/(X+v)$ gives a value at least 1 at the hit. Consequently
\[
 P_*\le1-R,\qquad R=\frac{x}{(1+z-x)(m+z)} .
\]
The logarithmic derivative of $R+R^2/2$ with respect to $\log x$ is at most $(1+z)(2+2R)/(2+R)\le2$, since $R\le1/(n+1)$ and $z(1+R)\le1$. Thus $R+R^2/2\ge T$ follows by checking $x=z$, where it reads
\[
 \frac{2n+3}{2(n+1)^2}\ge\frac{2m}{n(n+m)} .
\]
The worst case is $m=n-1$, with difference of the cross-products $n+4$. Use $-\log(1-R)\ge R+R^2/2$.

Now take $x>\max(1/2,z)$. For $a,b\ge0$ set
\[
 B(a,b)=\frac{\Gamma(a+b+1)}{\Gamma(a+1)\Gamma(b+1)}p^a q^b .
\]
We allow $-1\le a<0$ when needed, with $1/\Gamma(0)=0$. For a fixed $\delta\ge0$ chosen below, define
\[
 M(X,Y)=B(X-x,Y+k(x+\delta))/B(X,Y).
\]
Stop at a hit or when $X<x$. Before stopping $X\ge x,Y>0$. Pascal's recurrence gives
\[
 \frac X{X+Y}M(X-1,Y)+\frac Y{X+Y}M(X,Y-1)=M(X,Y).
\]
Indeed the powers of $p,q$ enter the ratio only through a constant. On the step to $X<x$, the displaced first argument is still at least $-1$, so all stopped values are nonnegative. The finite stopping identity implies
\begin{equation}\label{stop}
 \E[\ind_{\rm hit}M(X,Y)]\le M(m,n).
\end{equation}

At a hit with $X=j$, necessarily $Y=\lfloor k(j-x)\rfloor$, since only erasing a blue letter can cause a hit. Put $t=j-x$, $f_j=\{k(j-x)\}$ and $o_j=z f_j$, using braces for fractional part. For fixed $X\ge x$, with $\psi=(\log\Gamma)'$ and $v=k(x+\delta)$,
\[
 -\partial_Y\log M=\int_0^v\psi'(Y+1+s)\dd s
 -\int_0^{v-x}\psi'(X+Y+1+s)\dd s\ge\frac{x}{Y+v+1}.
\]
Here $\psi'(u)=\sum_{i\ge0}(u+i)^{-2}$ decreases and is at least $1/u$. Integrating up to $kt$ gives
\begin{equation}\label{extra}
 \log\frac{M(j,Y)}{M(m,n)}\ge
 \log\frac{M(t+x,kt)}{M(m,n)}+\frac{x o_j}{j+\delta+z}.
\end{equation}
We first treat the continuous boundary, then use the last summand when the continuous comparison alone falls short.
\section{The starting likelihood}
For $a>0$ put
\[
 G(a)=\log\Gamma(1+a)-a\log a+a,\qquad
 A(s)=1/s-1/(\ee^s-1),
\]
with $G(0)=0$. We use
\begin{equation}\label{dig}
 G'(a)=\int_0^\infty\ee^{-as}A(s)\dd s,\qquad
 \tfrac12\ee^{-s/4}\le A(s)\le\tfrac12\quad(s>0).
\end{equation}
For the identity, differentiate both sides using the series for $\psi'$ and use the vanishing limit at infinity. The latter follows for $G'$ from the usual digamma asymptotic. The function $A$ decreases from $1/2$ since $2\sinh(s/2)\ge s$. For $s\le3$, comparison of coefficients in
$(12-6s+s^2)(\ee^s-1)\ge12s$ gives $A(s)\ge1/2-s/12$. Concavity and the endpoint values give $1-s/6\ge\ee^{-s/4}$ on this interval. For $s\ge3$, $s A(s)\ge1-3/(\ee^3-1)>4/5$, while $s\ee^{-s/4}/2\le2/\ee<4/5$. In particular $G'$ is positive and decreasing, $aG'(a)=\int_0^\infty\ee^{-v}A(v/a)\dd v$ increases to $1/2$, and $0\le-G''(a)\le1/(2a^2)$.

Write $M_0$ for $\delta=0$. For $m\ge32$ use the upper bound
\[
 g(d)=\min\{-\tfrac12\log(1-d^2),1+\tfrac12\log m\},
\]
omitting the first argument when $d=1$. Put $F(v)=(1+v)\log(1+v)-v$, with $F(-1)=1$. In $-\log M_0(m,n)$ the part obtained by replacing $\log\Gamma(1+a)$ by $a\log a-a$ equals
\begin{align}
 m\{F(-d)+k F(d)-F(\beta d)/p\}
 &\ge T-\tfrac23 q\beta x d^2+
 \tfrac13 q(1+\beta^2)x d^3(1-3\beta d/5).\label{entropy}
\end{align}
Indeed $F(v)=\sum_{i\ge2}(-v)^i/[i(i-1)]$ on $[-1,1]$. Terms $2j$ and $2j+1$ of the expression in braces sum to
\[
 \frac{(1-\beta^{2j})d^{2j}}{p(2j)(2j-1)}
 \left(1-\beta d\frac{2j-1}{2j+1}\right).
\]
Retain the first two pairs and use $1-\beta^2=4pq$.

The $G$ terms in $\log M_0(m,n)$ sum to
\[
 G(N+(k-1)x)-G(N)+G(m)-G(m-x)+G(km)-G(k(m+x)).
\]
The first difference is at most $\tfrac12\log(1+\beta d)\le\beta d/2$. The other four terms equal
$\int_0^x[G'(m-y)-kG'(k(m+y))]\dd y$.
Monotonicity of $aG'(a)$ and its upper bound show that the integrand is at most
$\{1/(m-y)-1/(m+y)\}/2$.
The integral is also at most $G(m)\le1+(\log m)/2$, using $G(1)=1$. Thus all the $G$ terms together are at most $\beta d/2+g(d)$.

Increasing $\delta$ adds to $-\log M_0(m,n)$ at least
\begin{equation}\label{startshift}
 k\int_0^\delta-\log\left(1-\frac{p(2x+s)}{m+x+s}\right)\dd s
 \ \ge\ \frac{q\delta(2x+\delta/2)}
 {m+qx+(1-p/2)\delta (x+\delta/3)/(2x+\delta/2)} .
\end{equation}
The first estimate follows by differentiating the shifted arguments and using the decrease of $G'$. For the second, use $-\log(1-v)\ge v/(1-v/2)$ and Jensen's inequality for the reciprocal with weight $2x+s$. The weighted mean of $s$ is $\delta(x+\delta/3)/(2x+\delta/2)$.

\section{The likelihood on the continuous boundary}
Let $T_0=t+x/2$, $r=x/T_0$, $u=r/2$ and $w=1/x$. Here $0<u\le1$. Before the displacement the arguments are $(t+x,kt)$, and after the displacement with $\delta=0$ they are $(t,k(t+x))$.

\subsection{Main terms and the six remainders}
In $\log M_0(t+x,kt)$ the main terms give
\[
 \frac{T_0}p\{F(\beta u)-F(-\beta u)-\beta[F(u)-F(-u)]\}.
\]
Only odd powers remain and all their coefficients are nonnegative. Keeping degrees three, five and seven gives the lower bound
\begin{equation}\label{wallmain}
 \beta x\frac{q r^2}{6}
 \left(1+\frac{3(1+\beta^2)r^2}{40}+
           \frac{(1+\beta^2+\beta^4)r^4}{112}\right).
\end{equation}
The remaining terms are
\[
 G((k+1)t+kx)-G((k+1)t+x)+G(t+x)-G(t)+G(kt)-G(k(t+x)).
\]
With $a=\ee^{-ts},b=\ee^{-xs}$, formula \eqref{dig} writes this as an integral of $A(s)/s$ times
\[
 a(1-b)(1-a^k)-a^k(1-b^k)(1-a)\ge0.
\]
Indeed $1-a^k\ge k a^{k-1}(1-a)$ and $1-b^k\le k(1-b)$. At $t=0$ the coefficient vanishes. The sign permits replacing $A(s)$ in the combined integral by $\ee^{-s/4}/2$. The logarithmic integral then yields $\tfrac12\log(P_+/P_-)$ as a lower bound, where $c=1/4$ and
\begin{align*}
 P_+&=((k+1)t+kx+c)(t+x+c)(kt+c),\\
 P_-&=((k+1)t+x+c)(t+c)(k(t+x)+c).
\end{align*}
Since $P_+-P_-=k(k-1)tx(t+x)$,
\begin{equation}\label{wallpref}
 \tfrac12\log(P_+/P_-)\ge (P_+-P_-)/(P_++P_-)=\beta u L,
 \qquad L=\frac{2(1-u^2)}{F_++F_-},
\end{equation}
where
\begin{align*}
 F_+&=(1+\beta u+pcrw)(1+u+crw)(1-u+zcrw),\\
 F_-&=(1-\beta u+pcrw)(1-u+crw)(1+u+zcrw).
\end{align*}

\subsection{Cost of the additional displacement}
The decrease of the boundary log likelihood when $\delta$ is increased from zero is
\[
 k\int_x^{x+\delta}\left[\log\frac{t+s}{t+qs}
     +G'(k(t+s))-G'((k+1)t+ks)\right]\dd s.
\]
The logarithm is concave in $s$. Replace it by its value at the midpoint $\bar x=x+\delta/2$, then bound the integral of the reciprocal between its two arguments by the trapezoidal rule. For the derivative difference use $-G''(a)\le1/(2a^2)$ and $s\ge x$. The cost is at most
\begin{equation}\label{wallcost}
 \frac{q\delta\bar x}{2}\left(\frac1{t+q\bar x}+\frac1{t+\bar x}\right)
 +\frac{p\delta t}{2(t+x)(t+qx)}.
\end{equation}

\section{Polynomial comparisons}
For the rest of this section $m\ge32$. Define $\sigma=1-z=\beta/q$ and $A=\delta/(\sigma x)$, reusing the letter $A$ without an argument. Combining \eqref{entropy}--\eqref{wallcost} gives
\begin{equation}\label{collected}
 \log\frac{M(t+x,kt)}{M(m,n)}-T\ \ge\
 x\{\beta(W_0-W_1+I_0)+I_1\}-g(d),
\end{equation}
where
\begin{align*}
 W_0={}&\frac{q r^2}{6}\left(1+\frac{3(1+\beta^2)r^2}{40}
       +\frac{(1+\beta^2+\beta^4)r^4}{112}\right)+wuL,\\
 W_1={}& A r\left\{\frac{1+\sigma A/2}{2}
 \left[\frac1{1+\beta u+q\sigma A u}+\frac1{1+u+\sigma A u}\right]
 +\frac{z w(1-u)}{2(1+u)(1+\beta u)}\right\},\\
 I_0={}&-\frac23 qd^2-\frac{wd}2+
 \frac{A(2+\sigma A/2)d}
 {1+qd+(1-p/2)\sigma A d(1+\sigma A/3)/(2+\sigma A/2)},\\
 I_1={}&q(1+\beta^2)d^3(1-3\beta d/5)/3 .
\end{align*}
We choose $A=7w/25$ for $x<1$, and $A=w/(2+5w/4)+2qd/3$ for $x\ge1$.

\begin{lemma}\label{poly}
If $m\ge100$, for every possible hit,
\begin{equation}\label{margin}
 \log\frac{M(t+x,kt)}{M(m,n)}-T\ge\alpha\beta d+\gamma m d^4-g(d),
\end{equation}
where $(\alpha,\gamma)=(1/25,0)$ for $x<1$, $(1/10,1/10)$ for $x\ge1$, and the stronger pair $(1/4,1/8)$ may be used for $x\ge3,\ d\le1/4$.
\end{lemma}
\begin{proof}
We describe the full finite sign checks. For $x<1$ only $W_0-W_1\ge0$ is needed. Indeed $I_1\ge0$, $d,xd\le1/100$ and $\sigma A d\le0.28/100$, so that
\[
 I_0/(wd)\ge -2/300-1/2+0.56/1.0128>1/25 .
\]
Here $1\le w\le2$, $\beta\ge(w-1)/(w+1)$ since $x\ge z$, and $u\le1/(2w-1)$ since $j\ge1$. For adjacent $a,b$ in the list
\[
 1,\ 9/8,\ 5/4,\ 11/8,\ 3/2,\ 13/8,\ 7/4,\ 29/16,\ 15/8,\ 31/16,\ 63/32,\ 2
\]
use the box $(a-1)/(a+1)\le\beta\le1$, $a\le w\le b$, $0\le u\le1/(2a-1)$.

For $x\ge1$ the polynomial test is
\begin{equation}\label{test}
 \beta(W_0-W_1+I_0-\alpha wd)+I_1-\gamma d^3\ge0.
\end{equation}
Since $j\le m$, $u\ge d/(2-d)$. Use $u=dv$ for $u\le d$ and $d=uv$ otherwise. Each row below uses $\beta\in[0,1]$ and lower bound zero for $w$. The labels refer to the two positive values of $\gamma$ in the lemma.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$\gamma$ & substitution & $w$ upper bound & $d$ or $u$ interval & $v$ interval\\
\midrule
$1/10$&$u=dv$&1&$[0,1/12]$&$[1/2,1]$\\
 &$u=dv$&$1/2$&$[0,1/2]$&$[1/2,1]$\\
 &$u=dv$&$1/2$&$[1/2,1]$&$[2/3,1]$\\
 &$d=uv$&$1/2$&$[0,1]$&$[0,1]$\\
 &$d=uv$&1&$[0,1/10]$&$[0,1]$\\
 &$d=uv$&1&$[0,1/2]$&$[0,1/5]$\\
 &$d=uv$&1&$[0,1]$&$[0,1/25]$\\
\midrule
$1/8$&$u=dv$&$1/3$&$[0,1/4]$&$[1/2,1]$\\
 &$d=uv$&$1/3$&$[0,1]$&$[0,1]$\\
\bottomrule
\end{tabular}
\end{center}
For the first seven rows, $w>1/2$ implies $d<1/50$. Thus when $d=uv$, $u\ge1/10$ implies $v\le1/5$ and $u\ge1/2$ implies $v\le1/25$. This proves coverage.

For each test substitute $p=(1-\beta)/2,q=(1+\beta)/2,z=p/q$ and clear the displayed denominators, all positive at the actual parameters. For a variable $s\in[a,b]$ of degree $n$ replace each $s^j$ by $(a+bv)^j(1+v)^{n-j}$. This is substitution $s=(a+bv)/(1+v)$ followed by multiplication by a positive factor. Iterating for all variables, nonnegative coefficients suffice on the entire closed box, by continuity at the endpoints. The script \textnormal{dkw\_poly\_plain.py} constructs a common denominator by explicit products using integer coefficients. The 20 tests above contain $417\,584$ coefficients, $390\,919$ positive and the rest zero. This proves the stated comparisons via \eqref{collected}.
\end{proof}
\section{The distance past the barrier}
Assume $m\ge100$. In Lemma \ref{poly} use the strongest applicable comparison, and put
\[
 \Delta=g(d)-\alpha\beta d-\gamma m d^4 .
\]
If $\Delta\le0$, equations \eqref{stop}, \eqref{extra} and \eqref{margin} finish the proof. We next locate and settle the remaining case.

\subsection{Localization}
For $d>4/5$, $md^4/10>1+(\log m)/2$ by comparison at $m=100$ and differentiation. For $1/4\le d\le4/5$, $g(d)\le d^2/[2(1-d^2)]\le md^4/10$ since $d^2(1-d^2)>1/20$. Thus $\Delta>0$ implies $d<1/4$ and $g(d)\le(8/15)d^2$.
Let $y=x/\sqrt m$ and $\epsilon=1/\sqrt m$, so $d=\epsilon y$. For $x\ge1$ we have $y^2<16/3$, and for $x<1$ we have $y<1/10$. In the ranges $x<1$ and $1\le x<3$, respectively, $\beta<(40/3)d<0.134$ and $\beta<(16/3)d\le0.16$. For $x\ge3$ we have $\beta<4\epsilon y(8/15-y^2/8)<0.18$, by maximizing the cubic. In particular
\begin{equation}\label{range}
 y<2.4,\qquad 1/2<q<0.59,\qquad 0<\beta<0.18,\qquad \delta+z\le2 .
\end{equation}
The last bound follows from $1-z<0.31$ and $x A\le1/2+2qy^2/3$ for $x\ge1$, while $x A=0.28$ for $x<1$.

Write $\pi_j$ for the probability of a hit with $X=j$. By $\ee^v\ge1+v$ and \eqref{extra},
\[
 1\ge\ee^{T-\Delta}\left[P_*+\sum_j\pi_j\frac{x o_j}{j+\delta+z}\right].
\]
It suffices to check
\begin{equation}\label{pay}
 \frac{\ee^T}{d^2}\sum_j\pi_j\frac{x o_j}{j+\delta+z}\ge\frac{\ee^\Delta-1}{d^2}.
\end{equation}
The right-hand side is bounded above by
\begin{equation}\label{need}
 \frac1{1-d^2}\left[\frac1{2(1-d^2)}-\frac{y^2}{10}\ind_{\{x\ge1\}}\right]_+ ,
\end{equation}
using $\ee^\Delta-1\le\Delta\ee^\Delta$ and $\ee^\Delta\le(1-d^2)^{-1/2}$.

\subsection{A first-hit lower bound}
Fix $j$ and put $s=j/m$, $d'=(x+o_j)/m$, $b=s-d'$, $a=s-qd'$. At the corresponding site the remaining blue count is $nb$ and the total count is $Na$. We use only sites with $0<b<s<1$. The probability of visiting the site without any first-hit restriction is
\[
 H_j=\binom m j\binom n{nb}\bigg/\binom N{Na}.
\]
Given this visit, the $l=N(1-a)$ erased letters have uniform order. Give a blue erasure increment $+1$, a red one $-k$. The sum is $k(x+o_j)$. Require the last letter to be blue and the other $l-1$ letters in reverse order to have strictly positive nonempty partial sums. Then every nonempty suffix of the original sequence has sum at least 1, strictly larger than the actual overshoot $k o_j=f_j<1$. This is sufficient for a first hit.

For $h$ increments of total $v>0$ bounded above by 1, at least a fraction $v/h$ of cyclic starting positions yield strictly positive partial sums. To see this, extend partial sums by $S_{i+h}=S_i+v$ and set $J_i=\min_{r\ge i}S_r$. Each increase of $J_i$ is at most 1 and corresponds to a successful start at $i$. The total increase over a period is $v$. Starting positions are counted with multiplicity. Since $k(x+o_j)-1>0$, exchangeability now gives
\begin{equation}\label{ballot}
 \pi_j\ge H_j\frac{n(1-b)}{l}\frac{k(x+o_j)-1}{l-1}
 \ge H_j\frac{q^2(x+o_j-z)}{m(1-s+qd')}.
\end{equation}
The second bound uses $1-b\ge1-a$ and $kp=q$.

\section{Averaging over nested windows}
For $h>0$ set
\[
 \mathcal J_h=\{j:|2j/m-1-d|\le h\},\qquad
 V=d+\epsilon^2,\quad R=(h+d+2\epsilon^2)^2 .
\]
Use only $R<1$. Then $|2s-1|,|2b-1|,|2a-1|\le\sqrt R$ throughout the window. This gives the interior conditions above, including $l>1$.

\subsection{Local hypergeometric masses}
For $\mathcal S(t)=-t\log t-(1-t)\log(1-t)$ let
$I=N[\mathcal S(a)-p\mathcal S(s)-q\mathcal S(b)]$.
Stirling's inequality with remainder \cite{robbins} gives
\begin{align}
 H_j&\ge \frac1{\sqrt{2\pi q m}}\sqrt{\frac{a(1-a)}{s(1-s)b(1-b)}}
      \exp\left[-I-\frac{2\epsilon^2}{3(1-R)}\right]\notag\\
 &\ge \frac2{\sqrt{2\pi q m}}\exp\left[-I-\frac{2\epsilon^2}{3(1-R)}\right].
 \label{hg}
\end{align}
In the denominator binomial coefficient the Stirling main term is an upper bound, since the logarithmic factorial remainder is positive and decreasing. The two numerator coefficients cost at most $1/[12ms(1-s)]+1/[12nb(1-b)]$ in the exponent. For the second line use $a=ps+qb$ and the concavity of $s(1-s)$.

Let $Z$ be a random convex combination of $b,a,s$ with weights uniformly distributed on the simplex. The second divided difference formula gives
\[
 I=\frac{qm(d')^2}2\E\frac1{Z(1-Z)} .
\]
In detail, integrate $-\mathcal S''(ub+va+(1-u-v)s)$ over the triangle $u,v\ge0,u+v\le1$. The result is the second divided difference of $-\mathcal S$. Multiplication by $N(a-b)(s-a)$ gives $I$. Moreover
\[
 \E Z=(b+a+s)/3,\qquad
 \operatorname{Var}Z=\{(s-b)^2+(s-a)^2+(a-b)^2\}/36 .
\]
Using \eqref{range}, $d'\le V$ and $|2s-1-d|\le h$,
\[
 \E(2Z-1)^2\le J=(h+0.06d+1.06\epsilon^2)^2+0.18V^2 .
\]
The mean estimate uses $\beta/3\le0.06$ and $2(1+q)/3\le1.06$. The variance estimate uses $(1+p^2+q^2)/9\le0.18$. Since $(2Z-1)^2\le R$,
\[
 I-T\le 2q\{2y\epsilon+\epsilon^2+(y+\epsilon)^2 J/(1-R)\}.
\]
Consequently $\ee^T H_j\ge2C_h/\sqrt{2\pi q m}$ with
\begin{equation}\label{loss}
 C_h=\exp\left\{-2q[2y\epsilon+\epsilon^2+(y+\epsilon)^2J/(1-R)]
                     -\frac{2\epsilon^2}{3(1-R)}\right\}.
\end{equation}

\subsection{A lower bound for the fractional parts}
In the range \eqref{range}, $1<k<2$. In lowest terms its denominator $r_0$ lies between 2 and $m$. Each complete period of $f_j=\{k(j-x)\}$ consists of $r_0$ equally spaced points with a common shift. For $r_h=(h-2/m)_+$,
\begin{align}
 \frac1m\sum_{\mathcal J_h}f_j&\ge A_1(h)=\min(r_h^2/2,r_h/4),\notag\\
 \frac1m\sum_{\mathcal J_h}f_j^2&\ge A_2(h)=\min(r_h^3/3,r_h/8).\label{arith}
\end{align}
Indeed the window contains $l'\ge hm-1$ consecutive integers. If $l'<r_0$, the sorted values are bounded below by $0,1/m,\ldots,(l'-1)/m$. Integrating up to $(l'-1)/m$ gives the first option in each minimum when $r_h>0$. If there are $b_0=\lfloor l'/r_0\rfloor\ge1$ complete periods, they contribute at least $b_0(r_0-1)/2\ge(l'-1)/4$ to the first sum. This uses $l'\le(b_0+1)r_0-1$ and $(b_0-1)(r_0-2)\ge0$. The minimum sum of squares over these periods is at least half the minimum sum, since $(2r_0-1)/(3r_0)\ge1/2$.

\subsection{Reduction to a one-dimensional check}
For each site,
\[
 (s+(\delta+z)/m)(1-s+qd')\le (1+qV+2\epsilon^2)^2/4,
 \qquad
 \frac{o_j(x+o_j-z)}x=z[(1-z/x)f_j+(z/x)f_j^2].
\]
Also $q^{3/2}z/\sqrt{2\pi}=\sqrt q(1-q)/\sqrt{2\pi}>1/8$, by checking $q=0.59$ with $\pi<22/7$. Select increasing window widths $h$. For any $\lambda\in[z/x,1]$ put $B_h=(1-\lambda)A_1(h)+\lambda A_2(h)$. Substitution of \eqref{ballot}, \eqref{hg} and \eqref{arith} in the left-hand side of \eqref{pay} yields the lower bound
\begin{equation}\label{nested}
 \frac{1}{\epsilon(1+qV+2\epsilon^2)^2}
     \sum_h C_h(B_h-B_{\rm prev}),
\end{equation}
where the first previous value is zero. To justify using cumulative lower bounds, assign each site its narrowest window. The weights $C_h$ decrease with width, so summation by parts gives nonnegative coefficients on all cumulative masses. Also $A_2\le A_1$, allowing the larger $\lambda$.

Partition $0\le y\le2.4$ into 240 intervals $[a,b]$ of length $1/100$. In \eqref{loss} and \eqref{nested} use $q=0.59$, $\epsilon=0.1$, $y=b$, $d=0.1 b$, and replace $1/m$ in $r_h$ by $0.01$. These changes decrease the prefactor, each window weight and each cumulative bound. The same summation by parts justifies the simultaneous changes. Use $\lambda=\min(1,0.1/a)$, taking 1 for $a=0$. Use widths $i/50$, $1\le i<50$, keeping $R<1$. In \eqref{need} replace $d$ by $0.1b$ and subtract $a^2/10$ inside the brackets only when $a>0.1$, which ensures $x>1$.
The script \textnormal{dkw\_ballot.py} checks $10\,188$ windows. For an exponential $\ee^{-v}$ it uses zero if $v>16$, and otherwise $(1-v/2^{16})^{2^{16}}$ rounded down to multiples of $10^{-22}$ at the start and after each squaring. The lower bound minus the required upper bound exceeds $0.0303$ on every interval. This proves \eqref{pay} and completes the case $m\ge100$. Appendix \ref{six} gives an alternative using eleven windows.
\section{Extending the continuous comparison to some smaller sizes}
\begin{lemma}\label{extend}
When $m\ge32$ and $n\ge2m$, the continuous log ratio in \eqref{extra} is at least $T$ for $x>\max(1/2,z)$.
\end{lemma}
\begin{proof}
Now $\beta\ge1/3$. We indicate exactly which polynomial boxes are reused or added. For $x<1$, the 11 boxes verifying $W_0-W_1\ge0$ do not involve $m$. One extra box with $1\le w\le3/2$, $1/3\le\beta\le1$, $0\le u\le1$ gives $W_0-W_1\ge2wu/25$. Since $u\ge d/2$, this gives an extra $wd/25$ for $w\le3/2$. For $w\ge3/2$ we have $x\le2/3$. Take $(x_0,c)=(1,1/25),(2/3,0)$ in the two respective cases, $d_0=x_0/32$. Then $x\le x_0$ and $\sigma A d\le(7/25)/32$, so
\[
 \frac{W_0-W_1+I_0}{wd}\ge
 c+\frac{14/25}{1+d_0+(7/25)/32}-\frac12-\frac{2x_0d_0}3
 >\frac{3d_0}{2(1-d_0^2)} .
\]
Multiplication by $\beta d$ suffices to pay for $g(d)$.

For $1\le x\le3$, use \eqref{test} with $\alpha=3/20,\gamma=1/10$, $\beta,w\in[1/3,1]$ and the following four boxes.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
substitution& $d$ or $u$ interval& $v$ interval\\
\midrule
$u=dv$&$[0,1/10]$&$[1/2,1]$\\
$d=uv$&$[0,1/4]$&$[0,1]$\\
$d=uv$&$[0,1/2]$&$[0,1/2]$\\
$d=uv$&$[0,1]$&$[0,1/5]$\\
\bottomrule
\end{tabular}
\end{center}
Coverage follows from $d\le3/32$. Now $\alpha\beta d\ge d/20>d^2/[2(1-d^2)]\ge g(d)$.

For $x\ge3$ and $d\le1/2$, use $\alpha=1/4,\gamma=1/8$. Reuse the final $d=uv$ box in Lemma \ref{poly}. For $u=dv$, add the two boxes with $1/3\le\beta\le1$ and
\[
 \begin{array}{lll}
 0\le w\le1/3,&0\le d\le1/3,&1/2\le v\le1,\\
 0\le w\le1/10,&1/3\le d\le1/2,&3/5\le v\le1 .
 \end{array}
\]
The second uses $x\ge32/3$ and $u/d\ge1/(2-d)$. Since
$g(d)\le d^2/2+d^4/[4(1-d^2)]\le d^2/2+d^4/3$ and
$\max_{d\ge0}\{d/2-11d^3/3\}=1/(3\sqrt{22})<1/12$, we have $\beta d/4+m d^4/8\ge g(d)$.

For $d\ge1/2$, $w\le1/16$ and the original boxes with $w\le1/2$ for $\gamma=1/10$ suffice. For $1/2\le d\le4/5$, $d^2(1-d^2)\ge3/16$ gives $md^4/10\ge d^2/[2(1-d^2)]$. For $4/5\le d\le77/80$ use $-\log(1-(77/80)^2)/2<(32/10)(4/5)^4$. For $77/80\le d\le1$ use $1+(\log m)/2<(m/10)(77/80)^4$, checked at 32 and then by differentiation. The script \textnormal{dkw\_ratio\_plain.py} checks the two logarithms by lower bounds on positive exponentials. The seven additional polynomial tests have $274\,944$ coefficients, $262\,820$ strictly positive and the rest zero.
\end{proof}

\section{The finite verification}
\subsection{Unbounded sample-size ratios for small first samples}
It remains to cover $m\le31$ with $n\ge5$ for $m=1$, $n\ge3m$ for $m=2,3$, or $n\ge2m$ for $m\ge4$, and then the finite ranges left over below $m=100$. In the unbounded ranges the corresponding upper bounds on $p$ are $1/6,1/4,1/3$.

For $0\le j\le m$ use the rank likelihoods of \cite{meng},
\[
 \Lambda_j(X,Y)=\frac{\binom Xj}{\binom{X+Y}j}\frac{\binom Nj}{\binom mj}.
\]
Set them to zero for $X+Y<j$. They start at 1, preserve conditional expectation when $X+Y>j$ and can only lose at $X+Y=j$. Indeed, the first ratio is the probability of drawing $j$ red letters when sampling $j$ of the remaining labels, which is unchanged on average by first deleting a random letter.

At a hit with $X=i$ we have $X+Y\le(i-qx)/p$, so for $j\le i$,
\begin{equation}\label{rank}
 \Lambda_j(X,Y)\ge\prod_{s=0}^{j-1}\frac{i-s}{m-s}\frac{m-ps}{i-(1-p)x-ps}.
\end{equation}
For $j>i$ use zero. In a rectangle $x\in(a,b]$, $p\in[c,d_0]$ only rows $i=\lfloor a\rfloor+1,\ldots,m$ are needed. In each factor put $x=a$ first. The denominator is now positive, since $i>a$ and $i>s$. As a function of $p$ the fraction is linear over linear, so its smaller endpoint value is a lower bound. Take the endpoints separately in each factor. Multiply the product by a lower bound for $\exp[-2(1-c)b^2/m]$ and call the result $L_{ij}$. It is at most $\ee^{-T}\Lambda_j$ throughout the rectangle.

It suffices on each rectangle to find weights satisfying
\begin{equation}\label{budget}
 v_j\ge0,\quad \sum_j v_j\le1,\qquad
 \sum_j L_{ij}v_j\ge1 \quad (\lfloor a\rfloor+1\le i\le m).
\end{equation}
Indeed the combination of the likelihoods is at least $\ee^T$ at any hit and has initial value at most 1. Optimality of the weights is immaterial.

The program \textnormal{dkw\_likelihood\_plain.py} uses a common denominator $2^{192}$ for product lower bounds and weights. Each row initially needs one unit. Process columns $j=1,\ldots,m$, updating the products for the still unpaid rows $i\ge j$. If placing the remaining budget on column $j$ suffices, accept the rectangle. Otherwise when $j\ge\lfloor a\rfloor+1$ put the smallest weight on this grid sufficient to finish row $j$. Deduct this weight from the budget and deduct its guaranteed contribution from each unpaid row. Round down every product and every contribution, and round up the weight. Stop unsuccessfully if a payment is impossible. The program checks zero remaining debt on success.

Start with $(1/2,m]$ and $[0,p_{\max}]$ for each $m$. An unsuccessful rectangle is bisected along $x$ if $2(b-a)>3b(d_0-c)$, and along $p$ otherwise. The endpoints use denominators $2^{27}$ and $12\cdot2^{27}$ respectively, and the common midpoint is rounded down and checked strictly interior. All 31 trees close, with $112\,494$ successful leaves, $40\,904\,526$ product updates and maximum depth 16.

\subsection{Direct path counts and exceptional values}
The remaining positive integers satisfy $m<n\le4$ if $m=1$, $m<n<3m$ for $m=2,3$, and $m<n<2m$ for $4\le m\le99$. For $d=h/(mn)$ let $C_j(i)$ count words ending with totals $i$ red and $j$ blue for which every prefix with totals $i',j'$ satisfies $ni'-mj'<h$. At a fixed $j$, use $0\le i\le\min(m,\lfloor(mj+h-1)/n\rfloor)$. Each legal entry at $j=0$ is one. Insert one blue and then any legal number of red letters to obtain
\[
 C_j(i)=\sum_{\ell=0}^{i}C_{j-1}(\ell)
\]
with illegal entries zero. The width increases by at most one, so the new column consists of partial sums with the final sum repeated if necessary. The required probability is $1-C_n(m)/\binom Nm$.

For integers $h\in[a,b]$ compare the exact probability at $a$ to a lower bound on $\exp[-2b^2/(mnN)]$. A floating-point logarithm suggests $b$, which is clipped to $[a,mn]$ and decreased until the integer test passes or a singleton is reached. No value of the logarithm is trusted for a decision. Each subsequent interval starts at the preceding right endpoint plus one. Both here and in \eqref{budget} a lower bound for $\ee^{-v}$ is
\[
 \left(\frac{2^{15}-v}{2^{15}+v}\right)^{2^{14}},\qquad 0\le v<2^{15},
\]
by $\atanh t\ge t$. Round the initial ratio and each of the 14 squares down to multiples of $2^{-320}$.

The script \textnormal{dkw\_lattice\_plain.py} checks $4\,859$ pairs and covers all $36\,261\,315$ positive mesh thresholds in $422\,260$ intervals. The only unresolved singletons are those in Theorem \ref{main}. For each one, direct integer comparison gives $P\sum_{j=0}^{24}T^j/j!>1$, proving strict failure. For real $d>0$, rounding up to the mesh leaves the probability unchanged and decreases the bound. In a failing cell the previous mesh point satisfies the bound, and the tail stays constant up to the failing right endpoint, giving the interval in the statement. This proves Theorem \ref{main}.\hfill$\square$

\section{Consequences}
At the two extra failing mesh points for $(2,4)$ and $(3,6)$ one has $T\le2/3<\log2$, so the two-sided bound is automatic. In the other three cases the two extreme orders at $d=1$ are disjoint and the two-sided probability is twice the one-sided probability, proving failure. At all other mesh points apply the union bound.

For the stronger adjusted inequalities observe that $1>c_N>N/(N+1)>(N-1)/N$, using $\log(1+2/N)=2\atanh(1/(N+1))$. All five exceptional points satisfy $P(1+2/N)^{NT/2}<1$, checked with integers by clearing the denominator of $NT/2$. For $m=n$ the reflection principle gives
\[
 -\log \Pp(D^+\ge j/m)=
 \log\frac{\binom{2m}m}{\binom{2m}{m-j}}
 =\sum_{i=1}^j2\atanh\frac{2i-1}{2m+1}
 \ge j^2\log(1+1/m)=2c_N\omega (j/m)^2 .
\]
The ratio $\atanh(v)/v$ increases, and equality holds at $j=1$. This proves Corollary \ref{finite} and the strengthened versions of (4.1) and (4.2) in Greene and Wellner \cite{gw}.

For a uniform sample of size $1\le l<N$ without replacement from any fixed finite population of size $N$, let $H_l,H'_{N-l},H_N$ denote the empirical distribution functions of the sample, its complement and the entire population. Then $H_l-H_N=(1-l/N)(H_l-H'_{N-l})$. Break ties in a fixed order. The selected and unselected labels form a uniform word, and retained ties merely restrict the set of prefixes. Thus for $v\ge0$
\begin{align}
 \Pp\{\sqrt l\sup_x(H_l(x)-H_N(x))\ge v\}
 &\le\exp\{-2N c_N v^2/(N-l)\},\\
 \Pp\{\sqrt l\sup_x|H_l(x)-H_N(x)|\ge v\}
 &\le2\exp\{-2N c_N v^2/(N-l)\}.
\end{align}
The other one-sided direction is the same. These imply (1.3) and (1.4) of \cite{gw} with constants 1 and 2. For even $N$, distinct population values and $l=N/2$, the first mesh point attains the first bound.

For values in $[a,b]$ with $a<b$, the sample mean minus the population mean is $\int_a^b(H_N-H_l)\dd x$, so
\[
 \Pp\{\overline X_l-\mu\ge v\}\le
 \exp\left\{-\frac{2lNc_N}{N-l}\frac{v^2}{(b-a)^2}\right\},\qquad v>0 .
\]
This implies the improvement discussed by Serfling \cite{serf} on p.~47 as quoted on p.~2 of \cite{gw}. It gives in particular the bound in Greene and Wellner \cite[eq.~(1.4)]{hyp}. For a separate argument treating product-weight samples via variances, see \cite{prod}. The argument for optimality in Corollary \ref{finite} applies to the one-sided supremum. It makes no claim of optimality for the mean.

\subsection*{Reproduction and scope}
From the accompanying \texttt{anc/} directory run \textnormal{python -B dkw\_all.py} using Python 3.10 or later. Progress goes to standard error and the final record to standard output. The driver reruns the checks and records the source digests. No previous result or third-party package is needed. Finite computations establish the stated sufficient inequalities, given the analytic reductions. In particular the derivation of \eqref{collected}, the coverage of the parameter boxes and the first-hit restrictions in \eqref{ballot} require mathematical review.

\begingroup\small\raggedright

\endgroup
\clearpage
\appendix
\section{A six-row alternative for the nested windows}\label{six}
The following check can replace the 240 subintervals at the end of Section 7. Suppose $\Delta>0$. If $y\ge0.35$, then $x\ge3.5$ and the strengthened pair $(\alpha,\gamma)=(1/4,1/8)$ in Lemma \ref{poly} implies $y^2<64/15$. Hence $0\le y\le2.07$ suffices.

Each row in the table covers $a\le y\le b$. As in Section 7, increase $\epsilon$ to $0.1$ and $y$ to $b$, and let $D=b/10$. Use
\[
 V=D+0.01,\quad R=(h+D+0.02)^2,\quad
 J=(h+0.06D+0.0106)^2+0.18V^2 .
\]
Compute $B_h$ from \eqref{arith} with $r_h=h-0.02$ and $\lambda=\min(1,0.1/a)$, using $\lambda=1$ on the first row. Start each row with $B_{\rm prev}=0$. Set $(q_0,P_0)=(0.59,1)$ on the first row and $(q_0,P_0)=(1/2,9/8)$ elsewhere. Define

\[
 E_h=2D+0.01+\frac{(b+0.1)^2J}{1-R},\qquad
 v_h=2q_0 E_h+\frac{1}{150(1-R)},\qquad
 C'_h=\left(\frac{16-v_h}{16+v_h}\right)^8.
\]
\[
 L=\frac{10P_0}{(1.02+q_0V)^2}
    \sum_h C'_h(B_h-B_{\rm prev}),\qquad
 U=\frac1{1-D^2}\left(\frac1{2(1-D^2)}-\frac{a^2}{8}\right).
\]

All widths satisfy $R<1$ and $0<v_h<16$, so $C'_h\le\ee^{-v_h}$ by $\atanh t\ge t$. The displayed entries require only rational operations.

\begin{center}\small
\begin{tabular}{@{}rrcrrrr@{}}
\toprule
$100a$ & $100b$ & $100h$ & $\lfloor10^4 L\rfloor$ &
$\lceil10^4 U\rceil$ & $\lceil10^4\max E_h\rceil$ & $\lceil10^4\cdot12DU\rceil$\\
\midrule
0 & 35 & 68 & 5262 & 5013 & 2915 & 2106\\
35 &104& 41, 56 & 5058 & 4956 & 10364 & 6185\\
104&136& 37, 52 & 3854 & 3813 & 14365 & 6223\\
136&156& 34, 49 & 2934 & 2883 & 16345 & 5397\\
156&176& 31, 45 & 2230 & 2186 & 17171 & 4616\\
176&207& 27, 40 & 1465 & 1413 & 18783 & 3509\\
\bottomrule
\end{tabular}
\end{center}

On the first row, \eqref{nested} and \eqref{need} give the result by $L>U$. For each remaining row put $t=q-1/2\in[0,0.09]$. Before replacing it by 1 in \eqref{nested}, the numerator factor is
\[
 P(q)=8\sqrt q(1-q)/\sqrt{2\pi}\ge (9/8)(1-3t/2).
\]
This follows by concavity and comparison at the two endpoints using $\pi<22/7$. The reciprocal squared denominator retains a fraction at least $1-2Vt\ge1-t/2$ of its value at $q_0$. Each exponential weight retains a fraction at least $1-2E_ht\ge1-4t$. Their product is at least $1-6t$. Apply this common factor to all window weights and then use summation by parts for the cumulative bounds. Thus the left-hand side of \eqref{pay} is at least $(1-6t)L$.

In the derivation of \eqref{need} retain both terms from $(\alpha,\gamma)=(1/4,1/8)$. Since $\beta=2t$ and $d\le D$, the right-hand side of \eqref{pay} is at most $U-t/(2D)$. The relaxed bracket is still positive since $\Delta>0$. The last column gives $12DU<1$, hence $U-t/(2D)\le(1-6t)U$. This proves \eqref{pay} on every row.

The optional file \textnormal{dkw\_six\_rows.py} checks this table separately. It uses no input files. The main verification still uses the finer grid described in Section 7. Run \texttt{python -B dkw\_six\_rows.py} separately. Compare the two outputs with \texttt{reference.json} and \texttt{six\_rows\_reference.json}, respectively, in the order just indicated.
\end{document}